\documentclass[11pt]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}\usepackage{lmodern,amsmath,amssymb,amsthm}\usepackage[hidelinks,pdfauthor={Lin Tao},pdftitle={Entropy stability under finite observations: polyhedral rigidity and quantum facial instability}]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\Tr}{\operatorname{Tr}}

\title{Entropy stability under finite observations: polyhedral rigidity and quantum facial instability}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\\small\texttt{lintao\_mailbox@163.com}}
\date{}
\begin{document}\maketitle
\begin{abstract}
How robust is the minimum entropy consistent with finite calibrated observations? For every fixed finite classical probability simplex and linear observation map, we prove a sharp trichotomy: the entropy deficit under absolute noise is identically zero, linear, or quadratic, according to the exact minimizing distributions. In contrast, for every fixed positive integer facial depth we construct a quantum state observation problem with a unique uniform-rank exact state, strictly positive measurement effects, and a sharp entropy deficit with arbitrarily small dyadic power. A one-sided quadratic entropy estimate near a flat nonzero spectrum converts the sharp state-recovery exponent without a logarithmic loss. We illustrate classical rigidity with a noisy stochastic one-bit communication protocol. The comparison distinguishes the geometry of compatible states from the singularity of the entropy function itself.
\end{abstract}

\section{Finite observation and entropy loss}
Let $\mathcal K$ be a compact set of states, $O$ a fixed finite list of calibrated linear observations, and $y$ an attainable exact record. Put
\[
\mathcal F_\delta=\{x\in\mathcal K:\|O(x)-y\|_\infty\le\delta\},\quad h(\delta)=\min_{x\in\mathcal F_\delta} S(x),\quad D(\delta)=h(0)-h(\delta).
\]
We take the Shannon or von Neumann entropy, in nats. All measurement outcomes are retained, and noise is deterministic entrywise absolute error. Every dimension, measurement and exact record is held fixed as $\delta\downarrow0$. The question is about the minimum compatible entropy, not uncertainty in a direct entropy measurement or two-sided entropy continuity. The geometry of finite observation fibers differs markedly between a simplex and a positive semidefinite cone. Classical simplex results use the finite active-set structure; quantum construction exploits the established dyadic facial-reduction mechanism \cite{sturm,sremac}, with a sharp entropy-loss consequence. The general two-sided entropy bound \cite{audenaert} is not sharp for this one-sided question at a uniform-rank state.

\section{Classical rigidity}
\begin{theorem}\label{thm:classical}
Let $\mathcal K=\Delta_N=\{p_i\ge0,\sum_i p_i=1\}$, $O(p)=Ap$ for any fixed real matrix $A$, and $\mathcal F_0\ne\varnothing$. Set $S=H=-\sum p_i\log p_i$. If $h(0)=0$, then $D(\delta)=0$ identically. If $h(0)>0$, then as $\delta\downarrow0$,
\[
D(\delta)=\begin{cases}\Theta(\delta^2),&\text{every exact entropy minimizer is uniform on its support},\\\Theta(\delta),&\text{some exact entropy minimizer is nonuniform on its support}.\end{cases}
\]
Constants depend on the fixed problem. Neither full support nor a unique minimizing distribution is required.
\end{theorem}
\begin{proof}
The equality $\mathbf1^Tp=1$ and inequalities $-p_i\le0$, $Ap\le y+\delta\mathbf1$ and $-Ap\le-y+\delta\mathbf1$ have fixed normals. At each vertex a set of $N$ independent active normals, including normalization, must exist: otherwise a nonzero simultaneous null direction permits sufficiently small perturbations in both signs. The independent systems give finitely many affine candidate trajectories $p_B(\delta)=a_B+\delta b_B$. A trajectory feasible along a positive sequence tending to zero limits to an exact feasible vertex, because the independent active equalities persist at zero. Finitely many other trajectories can be excluded for all sufficiently small positive $\delta$ by continuity. Hence every relaxed vertex lies on one of finitely many trajectories from exact vertices. Strict concavity of entropy implies that every minimum is at a vertex. The finite positive entropy gap to nonminimizing exact vertices and continuity exclude their trajectories from relaxed minimizers for sufficiently small $\delta$.

At a minimizing trajectory $p=p_*+\delta b_B$ from an exact minimizer let $J=\{i:p_{*,i}>0\}$ and $t=\sum_{i\notin J}p_i$. Then $t=O(\delta)$ and $\sum_{i\in J}(p_i-p_{*,i})=-t$. Taylor expansion on the positive support and nonnegative conditional tail entropy give
\[
H(p)\ge H(p_*)+\sum_{i\in J}(-1-\log p_{*,i})(p_i-p_{*,i})-C\delta^2+t\log(1/t),
\]
with the zero-tail convention. In general the linear sum is $O(\delta)$. If $p_*$ is uniform on $j$ points it equals $-(\log j-1)t$, canceled for small $t$ by $t\log(1/t)$. There are finitely many minimizing trajectories, so the bounds are uniform.

For sharpness, take a minimizing $p_*$ with two positive coordinates and let $v=e_i-e_j$. The number $c=\|Av\|_\infty$ is nonzero, since otherwise both small perturbations $p_*\pm sv$ would be exact and strict concavity would contradict minimality. The actual relaxed law $p_*+\delta v/c$ is feasible for small $\delta$. For unequal coordinates select $p_{*,i}>p_{*,j}$; the derivative of entropy along $v$ is $\log(p_{*,j}/p_{*,i})<0$. For a uniform minimizer it is zero with strictly negative second derivative $-1/p_{*,i}-1/p_{*,j}$. This gives the matching linear or quadratic loss. Finally $h(0)=0$ implies zero loss by nonnegativity and nesting.
\end{proof}
The trichotomy is nonvacuous: exact observation of the first component of a binary law gives zero, quadratic and linear loss at $(1,0)$, $(1/2,1/2)$ and $(2/3,1/3)$, respectively. The result is local for a fixed finite alphabet and linear observations; it does not assert uniformity as dimension grows.

\section{Quantum facial instability}
\begin{theorem}\label{thm:quantum}
For every fixed $r\ge2$, $k\ge0$, there are $d=r+k$ and $r^2-1+k$ fixed binary effects $E_j$ on $\mathbb C^d$, satisfying $I/4\le E_j\le3I/4$, with exact record $1/2$ for each binary outcome. The exact density is unique, $\rho_*=P/r$ with $P$ a rank-$r$ projection. Its semidefinite feasibility problem has singularity degree exactly $k$. For all sufficiently small $\delta>0$,
\[
\max_{\rho\in\mathcal F_\delta}\tfrac12\|\rho-\rho_*\|_1=\Theta(\delta^{2^{-k}}),\qquad
\log r-\min_{\rho\in\mathcal F_\delta} S(\rho)=\Theta(\delta^{2^{1-k}}).
\]
Upper bounds hold for all mixed complex states; matching examples are real rank-$r$ states. The same exponents hold with real symmetric effects and real states, or a single strictly positive POVM with all outcomes retained. Constants may depend on $r,k$.
\end{theorem}
\begin{proof}
Label the anchors $0,\dots,r-1$ and auxiliary coordinates $z_1,\dots,z_k$. Let $D_i=|i\rangle\langle i|$, $X_{ij}=(|i\rangle\langle j|+|j\rangle\langle i|)/2$, and $Y_{ij}=(|j\rangle\langle i|-|i\rangle\langle j|)/(2\mathrm i)$. For $k\ge1$ choose centered observables
\begin{gather*}
D_{z_1},\qquad D_{z_{j+1}}-X_{0,z_j}\quad(1\le j<k),\\
(D_0-D_1-X_{0,z_k})/2,\qquad D_a-D_1\quad(2\le a<r),\\
X_{ab},Y_{ab}\quad(0\le a<b<r).
\end{gather*}
Each $O$ has operator norm at most one. Interpret it as a physical binary effect $E=(I+O/2)/2$ and complement, so the record condition is $|\Tr O\rho|\le4\delta$. For $k=0$ omit auxiliary rows and take $D_0-D_1$ as imbalance. For real states omit the $Y$ observables. Set $P=\sum_{a=0}^{r-1}D_a$; all centered expectations at $P/r$ vanish. A zero diagonal of a positive matrix forces its row and column to vanish. Thus the first row kills $z_1$, then each recurrence kills its next coordinate. The surviving anchor block is exactly $P/r$ by its equality and trace conditions. Combining all $M$ binary measurements into the single POVM $(E_j/M,(I-E_j)/M)_{j=1}^M$ changes the residual factor only to $4M\delta$.

For exact singularity degree, on the face supported by the anchors and $z_j,\dots,z_k$, an exposing positive semidefinite compressed linear combination of the equality matrices with zero combined right-hand side must annihilate the anchors, because $P/r$ is positive there. The trace coefficient is zero since only the trace equality has nonzero right-hand side in centered coordinates. The coefficient of each surviving cross entry $(0,z_l)$, $l\ge j$, comes from a unique recurrence or imbalance row; annihilation forces all these coefficients to be zero. The only surviving auxiliary term is a multiple of $D_{z_j}$, and any anchor block must vanish. Hence any nonzero valid exposure removes only $z_j$. Such an exposure exists by compressing the preceding recurrence (or the initial row). After exactly $k$ steps $P/r$ is relatively strictly feasible. Thus the least number of these facial reduction steps is precisely $k$ in both the real and complex cones.

For noisy data put $d_j=\rho_{z_jz_j}$ and $\tau=\delta^{2^{-k}}$. Positivity implies $|\rho_{ij}|^2\le\rho_{ii}\rho_{jj}$; consequently
\[
d_1\le4\delta,\qquad d_{j+1}\le\sqrt{d_j}+4\delta.
\]
Induction gives $d_j=O(\delta^{2^{-(j-1)}})=O(\tau^2)$. All anchor--auxiliary entries are $O(\tau)$ and auxiliary--auxiliary entries $O(\tau^2)$, even if imaginary or unobserved. The imbalance row bounds $|\rho_{00}-\rho_{11}|\le8\delta+|\Re\rho_{0,z_k}|=O(\tau)$, the other anchor differences are $O(\delta)$, and off-diagonals $O(\delta)$. Their trace is $1-O(\tau^2)$, so each diagonal differs from $1/r$ by $O(\tau)$. In fixed dimension the trace and operator norms of $\rho-P/r$ are $O(\tau)$. Full-rank $k=0$ gives the same conclusions directly with $\tau=\delta$.

A general one-sided entropy bound removes the logarithmic loss. If $\|\sigma-P/r\|_{\mathrm{op}}\le t$, then $\lambda_{\max}(\sigma)\le q=1/r+t$. For sufficiently small $t$, the spectrum $(q,\dots,q,1-(r-1)q,0,\dots)$ with $r-1$ copies of $q$ majorizes every spectrum with that cap, since its ordered partial sums are $\min(jq,1)$. Schur concavity therefore yields
\[
S(\sigma)\ge -(r-1)q\log q-[1-(r-1)q]\log[1-(r-1)q].
\]
This is smooth at $t=0$ with value $\log r$ and zero first derivative, giving $\log r-S(\sigma)\le C_rt^2$. In particular the entropy-loss upper bound is $O(\tau^2)$ without assuming a common support or excluding entropy gain.

For a matching state when $k\ge1$, take $p$ near $1/r$, set $d_1=\delta$, $d_j=p^{1-2^{-(j-1)}}\delta^{2^{-(j-1)}}$, and $c=\sqrt{p d_k}$. Let
\[
v=\sqrt p\,e_0+\sum_j\sqrt{d_j}\,e_{z_j},\qquad \rho=vv^T+(p-c)\sum_{a=1}^{r-1}D_a.
\]
The normalization equation $rp-(r-1)c+\sum_j d_j=1$ has a solution $p\in[1/(2r),2/r]$ by the intermediate value theorem, since its left-hand side tends uniformly to $rp$. For small $\delta$, $p-c>0$. All rows except the initial one are exact: $d_{j+1}=\sqrt{pd_j}$ and the imbalance is $p-(p-c)-c=0$. The initial expectation equals $\delta$, hence the state lies in the original physical noisy fiber. Since $D_0-D_1$ has norm one the trace distance is at least $c/2=\Omega(\tau)$. The $r$ positive eigenvalues are $\lambda=p+\sum_jd_j$ and $r-1$ copies of $\mu=p-c$. Their gap $g=\lambda-\mu=c+\sum_jd_j=\Theta(\tau)$; the trace equation gives $\lambda=1/r+(r-1)g/r$, $\mu=1/r-g/r$. Taylor expansion on these positive eigenvalues yields $\log r-S(\rho)=(r-1)g^2/2+O_r(g^3)$. For $k=0$, the diagonal perturbation transferring $\delta$ between two anchor weights gives both matching bounds. This completes the proof.
\end{proof}
In particular, exact uniqueness, flat nonzero spectrum, and interior measured probabilities cannot imply any positive dimension-independent power of minimum entropy stability. This concerns a sequence of fixed models indexed by depth, not a single finite model without a power-law bound. General LMI error bounds already contain dyadic powers \cite{sturm,sremac}; the relevant point here is attaining the corresponding squared entropy-loss exponent in explicit physical state observations. The entropy function is not the source of the arbitrarily slow observation-induced loss: at the target it is quadratically stable from below in the operator-norm distance itself.

\section{A physical classical-bit check}
Consider a sender with inputs $(i,s)$, $i\in\{0,\dots,n-1\}$, $s\in\{-1,1\}$, transmitting one classical bit, and receiver input $j$. Devices may use an arbitrary input-independent countable shared seed $R$; their conditional encoders and decoders may be stochastic. The conditional midpoint and counted seed formulation is also studied in \cite{midpoint}; here we retain an actual stochastic classical bit, and prove quantitative entropy-defect stability. The target binary table is $(1+s\delta_{ij})/2$. At exact data the diagonal extremes must hold at every positive-weight seed, so the two sender distributions for opposite signs have disjoint nonempty supports on the two-symbol alphabet. Each is a distinct deterministic bit, with the matching decoder deterministic. Thus conditional contrasts are $e_i e_j$ for signs $e_i$. The exact law of $X_i=e_0e_i$ has all first and second moments zero; conversely every such law gives an exact protocol. The seed entropy is at least the entropy of its induced sign law, equality attainable by using that law as seed.

This reduction survives raw noise linearly. For a fixed seed let $A_i$ be the difference of the two probabilities of transmitting bit $1$ and $B_j$ the difference of decoder probabilities given bits $1$ and $0$. Conditional contrasts are $A_iB_j$, with both factors in $[-1,1]$. Let $u$ be the largest conditional diagonal deficit among the $2n$ ideal extremes. Averaged entry error at most $\delta$ gives $\mathbb E u\le2n\delta$. For $u<1/4$, $A_iB_i\ge1-2u$ forces coincident signs and both magnitudes at least $1-2u$. Selecting signs deterministically from $A_i$ gives $|A_iB_j-e_ie_j|\le4u$. On other seeds choose arbitrary signs, with error at most $2\le8u$. It follows that the induced finite sign law satisfies moment errors at most $(16n+2)\delta$. No conditional measurements or additional shared resources have been used.

For instance, $n=3$ implies two balanced pairwise-independent signs, necessarily uniform on four patterns. More generally put $m=n$ for even $n$ and $m=n+1$ for odd $n$. For any fixed sign atom $e$ with first coordinate one and random sign vector $Z=(1,X_1,\ldots,X_{n-1})$, $\mathbb E(e\cdot Z)^2=n$ implies its mass is at most $1/n$, or $1/(n+1)$ for odd $n$ by the minimum squared odd dot product one. If a Hadamard matrix of order $m$ exists, its normalized rows truncated to $n$ columns retaining the initial constant column give a uniform $m$-atom exact solution. Distinct rows cannot coincide after deletion of at most one column, by full Hadamard orthogonality. Hence all exact entropy minimizers are uniform on $m$ atoms; the cap gives strict inequality whenever some positive weight is smaller than $1/m$. This exact relation to pairwise independence and Hadamard matrices is classical \cite{babai,gavinsky}. For the additional case $n=5$, the atom bound $1/6$ does not settle the optimum. We recall a direct chamber computation. In four relative signs $x_i$, a balanced pairwise independent law has the Walsh form
\[
p(x)=\frac{1+\sum_i a_i\prod_{j\ne i}x_j+b\prod_jx_j}{16}.
\]
The bijection $y_i=\prod_{j\ne i}x_j$ preserves parity. By sign changes and permutations assume $a_1\ge a_2\ge a_3\ge a_4\ge0$. Put $s=\sum_i a_i$. Nonnegativity is equivalent to $s-1\le b\le1-s+2a_4$, hence $a_1+a_2+a_3\le1$: the maximum absolute linear form in the two parity classes is respectively $s$ and $s-2a_4$. In differences $d_i=a_i-a_{i+1}$ ($a_5=0$), the base is the simplex $d_1+2d_2+3d_3+3d_4\le1$. The two affine $b$ bounds coincide on the outer facet. Consequently the lifted chamber is the convex hull of
\[
\begin{gathered}(0,\pm1),\quad ((1,0,0,0),0),\quad ((1/2,1/2,0,0),0),\\
((1/3,1/3,1/3,0),0),\quad ((1/3,1/3,1/3,1/3),1/3).\end{gathered}
\]
The first three vertices yield uniform eight-point laws; the next two are nontrivial mixtures of distinct coordinate-uniform laws, hence have entropy strictly above $\log8$. The final vertex has one atom $1/6$ and ten atoms $1/12$, giving entropy $\log12-(\log2)/6>\log8$. Strict concavity proves all minimizing laws uniform on eight points. For $6\le n\le8$, projection to four relative signs bounds entropy below by $\log8$, and truncated Sylvester Hadamard rows attain it. Equality forces zero conditional entropy given the first four signs, hence all minimizing full laws have uniform eight-point support. Thus for $2\le n\le8$ the exact minimum is $\log K$ with $K=2^{\lceil\log_2 n\rceil}$, and all minimizing laws are uniform. The chamber argument is a self-contained reconstruction, not a priority claim for exact pairwise independence optimization.

In all these cases (including the general Hadamard-compatible cases, with $K=m$), Theorem~\ref{thm:classical} and the raw-noise transfer show that the shared seed minimum entropy satisfies $\log K-h_R(\delta)=\Theta(\delta^2)$. The matching loss is attained by moving mass $\delta$ between two exact atoms (raw table discrepancy at most $\delta$). The shared seed may be countable, as entropy cannot decrease on passing from the selected finite sign law to its original seed. The exact-support minimum $K$ remains necessary for sufficiently small noise, since support at most $K-1$ would bound entropy by $\log(K-1)$. This is an explicit operational validation; we make no claim about arbitrary shared quantum resources, continuous seeds or shot counts \cite{devicente}.

\section{Scope}
The zero/linear/quadratic classical theorem uses fixed polyhedral fibers; the quantum family gives arbitrarily small dyadic exponents through exact positive-cone facial geometry even though its measurement effects are strictly positive. These are distinct quantitative mechanisms for determining entropy from incomplete finite records, not a claim that every quantum observation is unstable or that classical and quantum state spaces can be inferred from entropy stability alone. The results compare calibrated observation contracts, not physical implementations or general noisy preparation dynamics.
\paragraph{Use of AI.} This work was developed under the author's direction with extensive assistance from OpenAI ChatGPT in mathematical research and manuscript preparation.
\enlargethispage{2\baselineskip}

\end{document}